\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
\fi
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={One-bit timing references for detecting complex relaxation under detector blindness},pdfauthor={Mark Gladden},pdfsubject={C184 / A62U4-003, private final Pass B2 review draft}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\KL}{KL}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Law}{Law}
\DeclareMathOperator{\Exp}{Exp}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Ima}{Im}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\R}{\mathbb R}

\newcommand{\N}{\mathbb N}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\Hsq}{H^2}
\newcommand{\eref}[1]{\eqref{#1}}
\title{One-bit timing references for detecting complex\\relaxation under detector blindness}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{26 November 2026}
\begin{document}
\twocolumn[{\maketitle
\begin{abstract}
A detector can report the next completed turn of a diffusion after an unobserved recovery interval without revealing when it reopened. We study the time required to decide whether the actual slow relaxation poles of a specified smooth three-chamber material are real or have imaginary part at least $\theta$. With exponential recovery of rate $\gamma$, the timestamps alone require slow elapsed time of order $\theta^{-4}\gamma^{-2}$. One additional bit latched at reopening changes this cost according to its conditional expected number $K$ of pre-opening reference transitions. Exact real-valued report times and fresh exogenous seeds are also observed; the bit is the latch payload, not a bound on the whole record. If a tag survives with probability $q$ and has binary-channel reliability $a$, the optimal time is of order $\theta^{-4}/\{\gamma[\gamma+qa^2\min(1,\gamma K)]\}$. The constants are uniform at sufficiently small positive material widths, including fixed widths as $\theta$ decreases. The analytic proof uses the true turn-time determinant, a finite analytic family, and a local information bound at each reference boundary. A dithered phase reference with an independent stopping clock attains the bound; one threshold retains the timestamp-only order. Separate supplied Lean sources concern directional entropy bounds for complete fixed-address Boolean movies of a three-state chain and an adaptive elapsed-time converse on a countable table of finite plans. Their observation regimes, verification records and access limits are stated separately.
\end{abstract}
\vspace{0.6em}
\begin{center}\footnotesize Private final Pass B2 review draft, C184 / A62U4-003. Analytic and supplied formal scopes are distinguished in Section~\ref{sec:verification}.\end{center}
\vspace{0.6em}}]

\section{Introduction}\label{sec:intro}
Suppose a detector observes a particle only when a completed turn is reported. After each report the detector becomes blind, reopens at an unobserved random time, and waits for the next eligible turn. Can a single bit latched at reopening and delivered with the next report materially improve a test for complex relaxation? The answer depends on how the reference bit varies with elapsed time before it is latched. A threshold and a periodic phase reference have the same output alphabet but different boundaries as functions of the hidden opening time.

We study this question for an explicit smooth three-chamber diffusion. The decision concerns the sign of the squared half-difference of its two actual slow poles. The null includes driven materials with real poles, not only equilibrium. Our main result gives matching fixed-error elapsed-time orders in the pole margin, exponential recovery rate, reference-transition budget, tag erasure, and bit reliability. The material class and the observation channel are both part of the theorem. In particular, the detector identifies completed turns before imposing blindness or independent pulse loss.

Several parts of this problem already have strong foundations. Ge, Jia, and Jiang prove cycle-time symmetry and the renewal structure of successive completed cycles for circle diffusions \cite{ge2017}. Godr\`eche and Luck give the exact forward-recurrence transform and its equilibrium limit \cite{godreche2001}. These results explain why residual waiting times remain informative; we do not claim a new renewal transform. First-passage inference through a stochastic gate has also been developed directly: Kumar et al. reconstruct the ungated passage transform from two detection ensembles, including a ratio formula that does not require the gate rates \cite{kumar2023}.

Report-triggered random recovery is an established nonparalyzable dead-time model: missed events do not prolong the blind interval. Peterson computes finite-window interval distributions for an inhomogeneous Poisson source with an arbitrary random dead-time distribution \cite{peterson2021}. The present source is a material renewal process; our question is a spectral-sign testing cost with a constrained reference.

Information limits under dead time are likewise established. Jorgensen and Johnson derive local asymptotic normality, lower bounds and efficient estimators for periodic binary detection with causal observed gating, phasewise gating-frequency convergence and regular positive information \cite{jorgensen2026}. Their signal-parameter problem differs from the hidden-reopening, shrinking pole-margin experiment here. Table~\ref{tab:literature} compares hypotheses and observations; it does not claim to generalize those results.

The phase-bit construction uses the shared-dither asymmetric periodic features of Schellekens and Jacques \cite{schellekens2022waves,schellekens2022sketches}. Its signed-cosine demodulation is an existing primitive. What must be proved here is that an independent stopping clock enforces the expected pre-latch budget while preserving enough material information, and that no lawful encoder can improve the stated elapsed-time order. The quantitative likelihood-ratio-quantization analysis of Pensia, Jog and Loh \cite{pensia2024}, building on classical decentralized detection, is compatible with our result: a threshold of the local likelihood ratio is different from one threshold of an independent opening time. In our hard pair the opening time alone has identical distributions under both materials; information comes from its dependence with the later timestamp available to the decoder.

The proof has three material-specific ingredients. First, a periodic boundary determinant converts unsigned-turn data into the true pole discriminant at fixed positive widths. Second, a finite analytic-family secant argument gives the required Lipschitz control through the pole collision. Third, a local squared-root density bound charges each reference boundary by its probability of being reached before opening, while retaining the small hard-pair separation factor. These steps yield the combined resource law. Generic analytic identifiability or counting the transmitted bits would not yield it.

For comparison, Section~\ref{sec:movie} gives exact directional entropy bounds for a different experiment: the entire stationary Boolean movie of one fixed state of a three-state chain. Such coarse trajectory inference has direct predecessors \cite{amann2010,wu2025,fredkin1985}. Keeping that experiment separate prevents a movie theorem from being mistaken for a theorem about the delayed-turn detector, or a finite chain from being identified with the continuously recrossing path of a diffusion.

\begin{table*}[t]
\centering\small
\caption{Closest methodological comparisons. The source index gives manuscript versions, printed locators, and access limits. These works establish the credited methods; the last column specifies the distinct experiment used here.}\label{tab:literature}
\begin{tabularx}{\textwidth}{@{}p{0.18\textwidth}p{0.26\textwidth}X@{}}
\toprule
Primary source & Hypotheses and established conclusion & Relation to the present experiment \\
\midrule
Kumar et al. \cite{kumar2023}, Eq.~(4) & Independent gate keeps switching between active and inactive; two spatial initializations with equilibrated gate recover a first-passage transform. & Here blindness restarts after each report and opening then persists until detection. Only one regenerative launch ensemble is used; the target is a spectral-sign decision with an elapsed deadline. \\
\addlinespace
Peterson \cite{peterson2021}, Sections~2 and 4 & Inhomogeneous Poisson source, report-triggered random nonparalyzable dead time, finite window and initially active detector; numerical interval-distribution calculation. & The recovery mechanism has this precedent. Here the source is a non-Poisson renewal, initialization is a designated report, and the conclusion is an inverse testing law. \\
\addlinespace
Jorgensen--Johnson \cite{jorgensen2026}, Definition~1, Eq.~(5), Assumption~1 and Theorems~1--4 & Periodic latent Bernoulli events, observed causal gate, fixed bin dead time, phasewise gating-frequency convergence, identifiable smooth parameters and positive Fisher information. & Here the reopening time is latent, the source is a material renewal process, and a small discriminant margin and slow recovery are priced jointly with the reference budget. \\
\addlinespace
Schellekens--Jacques \cite{schellekens2022waves}, Proposition~3 and Section~6, Eq.~(35) & Shared dither with asymmetric periodic maps; quantized/complex feature products recover the desired Fourier component. & The demodulation is inherited, conditional on shared seed information. Additional constraints concern pre-opening transitions, noisy delayed delivery, and the material-testing risk. \\
\addlinespace
Pensia--Jog--Loh \cite{pensia2024}, Theorems~3.2 and 4.1 & Independent local samples under two specified laws, finite-output channels, Hellinger preservation and likelihood-ratio thresholds. & The encoder here sees the independent clock, while the decoder later sees its material-dependent partner $Y$. A monotone clock threshold is a different restricted channel. \\
\bottomrule
\end{tabularx}
\end{table*}

\section{Material and observation model}\label{sec:model}
\subsection{A fixed smooth material recipe}
Three unit chambers alternate with three gates of width $h$ on a circle of circumference $P=3(1+h)$. Indices are modulo three. Six unknown positive numbers
\begin{equation}\label{eq:ratebox}
\tfrac12\le l_i,r_i\le2\qquad (i=0,1,2)
\end{equation}
select the chamber forces. These numbers parameterize a material; they are not observed jump rates of its continuous trajectory.

Fix a smooth decreasing function $b$ on $[0,1/4]$, flat at both endpoints, with $b(0)=1$, $b(1/4)=0$ and $\int b=1/8$, and extend it by zero for arguments above $1/4$. Only nonnegative arguments occur below. In chamber $i$, at coordinate $x\in[0,1]$, put
\begin{equation}\label{eq:profile}
\begin{aligned}
c_i&=\tfrac43[1-(l_i+r_i)/8],\\
w_i(x)&=c_i+(l_i-c_i)b(x)+(r_i-c_i)b(1-x).
\end{aligned}
\end{equation}
Then $\int_0^1w_i=1$, $w_i(0)=l_i$, $w_i(1)=r_i$, and $w_i$ is uniformly positive. The force is $F=(\log w_i)'$ in a chamber and zero in a gate. It is smooth across the joins. Fix also a symmetric nonnegative smooth bump $\psi$ on $[0,1]$, flat at the endpoints and with integral one. The slow-time mobility $A(x)$ has reciprocal
\begin{equation}\label{eq:mobility}
\frac1{A(x)}=
\begin{cases}
\varepsilon,&\text{in a chamber},\\
\varepsilon+(1-\varepsilon h)\psi(y)/h,&\text{in a gate},
\end{cases}
\end{equation}
where $y$ is the rescaled gate coordinate. Each gate has total resistance one. We require $\varepsilon,h>0$ and $\delta=\varepsilon+h\le\delta_0$, with a sufficiently small fixed $\delta_0$. The backward generator is
\begin{equation}\label{eq:generator}
\mathcal L u=(A u')'+AFu'.
\end{equation}
The physical mobility is $\varepsilon A\le1$ and the physical generator is $\varepsilon\mathcal L$. Thus slow duration $n$ means physical duration $n/\varepsilon$. We fix and supply $\varepsilon,h$ and the slow time unit to the experimenter. Uniformity over widths means uniform constants for these separate experiments, not an uncalibrated change of the observed clock.

The shape functions $b,\psi$ are fixed once. An arbitrary unknown force profile is outside this model. The force is static during each run; competing materials in the statistical lower bound may have different forces. In particular the material lower pair is not asserted to share every local force ratio. The actual longitudinal affinity is
\begin{equation}\label{eq:affinity}
\mathcal A=\oint F\,dx=\sum_i\log(r_i/l_i).
\end{equation}

For this recipe, sufficiently small $\delta_0$ isolates a cluster consisting of zero and exactly two nonstationary eigenvalues $z_1,z_2$ of $\mathcal L$, counted with algebraic multiplicity. They are the slowest nonstationary cluster; Appendix~\ref{app:material} explains the exclusion of additional slow eigenvalues. Define
\begin{equation}\label{eq:discriminant}
e=\frac{(z_1-z_2)^2}{4}\in\R,\qquad
\mathcal H_0:\ e\ge0,\quad \mathcal H_1:\ e\le-\theta^2.
\end{equation}
Repeated real roots belong to the null. On the alternative the pair is conjugate and $|\Ima z_1|\ge\theta$. The physical frequency threshold is $\varepsilon\theta$. We impose no reality requirement on the fast spectrum.

\subsection{Turns, retention, and blindness}
Start at a specified chamber center and a designated initial registration at slow time zero. A core event is the first hit of a center different from the last center visited. This hysteretic convention suppresses immediate local recrossings. On the lift of the circle, a completed unsigned turn is the first hit of either neighboring period copy of the launch center. Failed returns to the original copy consume time. The successive completed-turn durations $T$ are independent and identically distributed by periodicity and the strong Markov property. Neither their orientation nor the intervening center word is supplied to the test.

This front end already identifies turns before losses are applied. A binary address pulse at every core event could implement the required parity bookkeeping when those pulses are reliable, but an ordinary continuously polled occupancy bit is not the same instrument. Missed internal center pulses cannot simply be relabeled as missed completed turns.

Independently retain each completed turn with unknown probability $p\in[p_*,1]$, where $p_*>0$ is fixed and known. Potential eligible pulses continue during blindness. After each registered turn the detector closes for a new independent $B\sim\Exp(\gamma)$, ignores eligible pulses until $B$, then registers the first eligible turn. This is nonparalyzable recovery: ignored pulses do not restart the clock. If $R_B$ is the forward residual of the eligible renewal process, the next observed gap is
\begin{equation}\label{eq:gap}
Y=B+R_B.
\end{equation}
The pairs $(B,Y)$ regenerate at registrations. In general $B$ and $R_B$ are dependent. We study $0<\gamma\le\gamma_0$, for a fixed sufficiently small $\gamma_0$.

\subsection{Lawful references and their cost}
After every completed public history, a fresh exogenous seed in a standard Borel space selects a locally finite piecewise-constant path $v:[0,\infty)\to\{-1,+1\}$. It may depend on that history, but not on current unreported material motion, the future $Y$, or privately retained earlier opening times. The seed kernel and the evaluation map from history, seed and time to $v(t)$ are measurable; tests are measurable as well. Conditional on a given public history, the seed mechanism is common to both hypotheses and independent of the current material motion and recovery clock. Its value $v(B)$ is latched at reopening. The one-bit payload is this latch value before the channel. With probability $1-q$ the tag is erased explicitly; otherwise it is flipped independently with probability $(1-a)/2$, where $q,a\in[0,1]$ are known. The reference and its seed do not alter the material, recovery clock, or pulse acceptance. No report is sent at reopening.

Let $\tau_j>0$ be the changes of the selected path. The requirement, after \emph{every} public history $\mathcal F$, is
\begin{equation}\label{eq:budget}
\E_{\rm seed}\sum_j e^{-\gamma\tau_j}
=\E_{\rm seed,B}\#\{j:\tau_j<B\}\le K.
\end{equation}
Initialization is free. $K$ bounds expected reference changes before latching, not a maximum on every realization, energy dissipation, processor work, time resolution, or the entropy in a dither. It counts boundaries of the mapping from opening time to the latched value; hardware may evaluate that mapping without physically generating every transition. A monotone threshold has at most one boundary, wherever placed.

The observed record through $n$ contains exact real-valued completed registration times, their received tags or erasures, and their exogenous seed values, together with the fact that no further registration occurred by $n$. Completion at the deadline is included. In the construction of Section~\ref{sec:upper}, the decoder has the exact continuous phase and stopping-clock seed values $U,L$. Thus \emph{one bit} counts the additional material-dependent latch payload; timing precision, seed precision and total communication are not charged by $K$.

The unfinished interval supplies no seed, tag, opening time, hidden turn count, or analog trace. Seeds are available to the local reference when generated and may be communicated with completed reports. An unfinished seed is ancillary: conditional on the completed history it is fresh, does not change $Y$, and has the same law under either material even after conditioning on terminal silence. This convention makes terminal censoring explicit. The analytic encoder class allows continuous fresh seeds and locally finite paths; the supplied formal class uses finite seeds and finite switch sets within a countable plan table (Section~\ref{sec:verification}). The similar censoring convention does not identify their physical or budget predicates. For $K=\infty$, the analytic lower bound also permits arbitrary measurable bit kernels depending on the current $B$ and fresh randomness, subject to the same absence of private cross-interval opening-time memory.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{detector_timeline.pdf}
\caption{The completed-turn detector. The unreported opening $B$ separates blindness from a residual wait. One sign is latched at $B$ and delivered at the exact timestamp $Y=B+R$, with its exogenous seed; no pulse is emitted at reopening. The record includes terminal silence, with the unfinished seed and tag hidden. The diagram is schematic, without an empirical time scale.}\label{fig:detector}
\end{figure}

\section{The elapsed-time law}\label{sec:main}
In the minimax definition below, $\gamma,q,a,K$ are supplied to the strategy. Let $n_*(\theta;\gamma,q,a,K)$ be the infimum of fixed slow horizons at which an admissible strategy and a test distinguish \eref{eq:discriminant}, each worst-case error being at most $1/8$. The maximization is over the six material parameters and $p\in[p_*,1]$; the widths and recipe are fixed as in Section~\ref{sec:model}. The test may randomize, and the encoder may adapt to completed histories. A failed acquisition before the deadline counts as an error, rather than removing that run from the experiment.

\begin{theorem}[Analytic: expected reference budget]\label{thm:main}
Fix $b,\psi$ and $p_*\in(0,1]$. There exist $\delta_0,\gamma_0,\theta_0,c,C>0$ such that for every supplied $\varepsilon,h>0$ with $\varepsilon+h\le\delta_0$, every $0<\theta\le\theta_0$, $0<\gamma\le\gamma_0$, $q,a\in[0,1]$ and $K\in[0,\infty]$, the experiment of Section~\ref{sec:model} satisfies
\begin{equation}\label{eq:mainlaw}
\frac{c\theta^{-4}}{\gamma[\gamma+qa^2\min(1,\gamma K)]}
\ \le n_*\le\
\frac{C\theta^{-4}}{\gamma[\gamma+qa^2\min(1,\gamma K)]}.
\end{equation}
The constants are uniform in these parameters and widths. Set $\min(1,\gamma K)=1$ at $K=\infty$. The lower bound holds with $\gamma$ and $p=1$ revealed. The upper allows unknown $p$. A single procedure not told $\gamma$ also attains the upper order on each sufficiently slow slice, with the conditional budget enforced on every history.
\end{theorem}

The adaptation gives a deadline of the stated order for each actual $\gamma$, not a finite horizon uniform down to $\gamma=0$. The result remains valid with widths fixed while $\theta\downarrow0$. It therefore tests the poles of the actual positive-width diffusion, rather than poles of a cubic approximation whose error is allowed to exceed $\theta^2$. In physical units the horizon is \eref{eq:mainlaw} divided by $\varepsilon$.

At $q=a=1$, bounded $K$ gives $n_*\asymp\theta^{-4}\gamma^{-2}$. If $K=\gamma^{-1/2}$ the order is $\theta^{-4}\gamma^{-3/2}$; if $K\asymp\gamma^{-1}$ it is $\theta^{-4}\gamma^{-1}$. Even revealing the exact $B$ with every completed report cannot improve the last order uniformly over the material class. A single threshold, including one chosen adaptively or randomly from the past, can improve constants but has the timestamp-only order. The interpolation upper in \eref{eq:mainlaw} uses the expected budget. A deterministic per-realization switch cap inherits the lower bound, but the same interpolation upper has not been established under that different constraint.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{reference_budget.pdf}
\caption{The resource expression in \eref{eq:mainlaw}, normalized by $\theta^{-4}$, for reliable surviving tags and $\gamma=10^{-2}$. The plotted function suppresses unknown comparison constants; it is neither measured performance nor an exact minimax time. Bounded transition budgets retain the $\gamma^{-2}$ order, while $K$ of order $\gamma^{-1}$ reaches the $\gamma^{-1}$ order.}\label{fig:budget}
\end{figure}

\begin{proposition}[Analytic: two recovery laws]\label{prop:clocks}
For the same material and completed-turn front end, timestamps with exponential recovery have
\begin{equation}\label{eq:timeonly}
n_*^{\rm exp}\asymp\theta^{-4}\gamma^{-2}
\quad(0<\gamma\le\gamma_0).
\end{equation}
If instead each blind interval is an unknown fixed duration $\tau$, then
\begin{equation}\label{eq:detdelay}
n_*^{\rm fixed}\asymp\theta^{-4}(1+\tau),
\qquad \tau\ge C_0\log(\mathrm e/\theta),
\end{equation}
for a sufficiently large family-dependent $C_0$. Both statements allow unknown retention bounded below. The fixed-delay statement is restricted to the displayed long-delay regime. Here $n_*^{\rm fixed}$ denotes the time order on each actual $\tau$-slice: one common procedure, given a horizon but not $\tau$, attains the upper guarantee by $C(1+\tau)\theta^{-4}$, while the lower bound holds even if $\tau$ is revealed. It is not a finite minimax deadline obtained by taking a supremum over all unbounded $\tau$.
\end{proposition}

At equal mean blind time, $\tau=\gamma^{-1}$, a fixed delay leaves a material-dependent residual after its support edge is removed. An unreported exponential delay also obscures that residual. The two penalties in \eref{eq:timeonly} have different origins: only $O(\gamma n)$ reports arrive, and the information in each hard-pair gap is only $O(\gamma\theta^4)$. The binary reference in Theorem~\ref{thm:main} addresses the second penalty. Appendix~\ref{app:clocks} proves Proposition~\ref{prop:clocks} and the unknown-rate statement.

\section{True poles from unsigned-turn times}\label{sec:determinant}
This section supplies the material facts needed by the timing theorem. Its proofs are analytic. The turn variable does not come from a fitted three-state generator.

\subsection{The periodic determinant and an auxiliary spectrum}
Let $M(s)$ be the one-period transfer matrix for $(u,Au')$ solving $\mathcal Lu=su$, and set $d=\det M(s)=\exp(-\mathcal A)>0$. The determinant is independent of $s$. If $\Phi(s)=\E e^{-sT}$, the boundary values at the two neighboring lifted copies are both one. Cayley--Hamilton applied across two periods gives
\begin{equation}\label{eq:evans}
\begin{aligned}
\Phi(s)&=\frac{1+d}{\tr M(s)},\\
E(s):=\Phi(s)^{-1}-1
&=\frac{\tr M(s)}{1+d}-1
=-\frac{\det(M(s)-I)}{1+d}.
\end{aligned}
\end{equation}
Thus $E$ has an entire continuation; its zeros, with algebraic multiplicities, are the periodic longitudinal eigenvalues. This uses the standard periodic boundary-determinant interpretation \cite{zumbrun2012}. Directional absorption has numerators $1$ and $d$, consistent with the cycle-time/direction independence proved for circle diffusions by Ge, Jia, and Jiang \cite{ge2017}. The transform identifies zero locations, not mode residues.

The factorization used in the statistical argument has a different spectrum. Put $v(x)=\exp(\int_0^xF)$ and $\kappa=i\sqrt d$. In $L^2(v\,dx)$ impose
\begin{equation}\label{eq:twist}
(u(P),Au'(P))=\kappa(u(0),Au'(0)).
\end{equation}
Because $|\kappa|^2v(P)=v(0)$, the form $\int Av|u'|^2$ defines a strictly positive self-adjoint realization of $-\mathcal L$ with this boundary condition. Its eigenvalues are $0<\lambda_1\le\lambda_2\le\cdots$. Its characteristic determinant is $-\kappa\tr M(s)$. Entire-function factorization, normalized at $s=0$, yields
\begin{equation}\label{eq:product}
1+E(s)=\prod_{j\ge1}(1+s/\lambda_j),\qquad
T\overset{\mathrm{law}}=\sum_{j\ge1}Z_j/\lambda_j,
\end{equation}
where the $Z_j$ are independent unit exponentials. These positive auxiliary rates are not the nonselfadjoint periodic poles $z_1,z_2$, nor separately observed physical stages of a turn. Coupled-boundary spectral determinants are treated systematically by Gesztesy and Kirsten \cite{gesztesy2019}; the boundary choice and uniform estimates here are adapted to this material.

Uniformly over the recipe,
\begin{equation}\label{eq:threephases}
\begin{gathered}
c\le\lambda_1\le\lambda_2\le\lambda_3\le C,\\
c\delta\le\sum_{j>3}\lambda_j^{-1}\le C\delta,
\qquad \lambda_{3+k}\asymp_k\delta^{-1}\quad(k\ge1\text{ fixed}).
\end{gathered}
\end{equation}
Appendix~\ref{app:material} proves these bounds by a three-dimensional trial space, cutting the form at the three centers, and bounding its Green trace. They imply a uniformly positive finite mean, uniform exponential tails, and smoothing by three nondegenerate exponential factors.

\subsection{Retaining a turn and fitting its pole discriminant}
Independent retention at probability $p$ compounds $T$ geometrically. If $X$ is an eligible gap, then
\begin{equation}\label{eq:thinning}
F_p(s):=\E e^{-sX}=\frac{p}{p+E(s)},\qquad
F_p(s)^{-1}-1=E(s)/p.
\end{equation}
Unknown positive $p$ therefore does not move the population zeros. Uniform finite-sample statements require $p\ge p_*$.

Analytic identifiability alone would not establish the time exponent. The needed stronger fact is a norm comparison for this \emph{prescribed finite-dimensional analytic family}. For a compact parameter set, including the width axes as analytic limits, the chamber and gate transfer equations depend real-analytically on their parameters. If $B_t(s)$ is an entire crossed numerator obtained from two admitted models, then on fixed disks
\begin{equation}\label{eq:secant}
\sup_D(|B_t|+|B_t'|)
\le C\norm{B_t}_{L^2(I)}
\le C'\max_{s\in\mathcal G}|B_t(s)|,
\end{equation}
where $I$ is a fixed nontrivial positive segment and $\mathcal G$ is a sufficiently fine fixed grid. The second inequality is understood with the same family's derivative control. Appendix~\ref{app:secants} gives the analytic-arc proof and its extension to shifted frequency segments. This is not a bound for arbitrary entire functions. The constants and required grid size are existence constants, not numerically certified conditioning estimates.

The first two contour power sums of the isolated cluster give
\begin{equation}\label{eq:powersums}
s_k=\frac1{2\pi i}\oint z^k\frac{E'(z)}{E(z)}\,dz,\qquad
e=\tfrac12s_2-\tfrac14s_1^2.
\end{equation}
The stationary zero contributes nothing to $s_1,s_2$. Combining \eref{eq:secant} with the contour bound gives Lipschitz control of $e$ by finitely many positive transform values, even at a repeated pole. Independent bounded observations $e^{-sX}$ have variance at most $1/4$. Consequently $O(\theta^{-4})$ complete eligible gaps suffice to estimate $e$ to $O(\theta^2)$ at fixed confidence. No empirical transform is evaluated on a negative real contour, and no division by $z_1-z_2$ is used.

\begin{proposition}[Analytic: turn information and polynomial bias]\label{prop:turns}
For the completed-turn experiment without detector blindness, the minimax slow time is $\Theta(\theta^{-4})$, uniformly in the small positive widths and unknown $p\ge p_*$. For each fixed integer $k\ge0$, the best degree-$(3+k)$ polynomial approximation to $E$ on a fixed nontrivial positive interval has error $\Theta_k(\delta^{k+1})$.
\end{proposition}

For the time upper bound, use the first $O(\theta^{-4})$ eligible gaps in the transform fit above. Their means are uniformly bounded because the slow turn rates stay bounded away from zero, the fast inverse rates have bounded sum, and $p\ge p_*$. Choose the deadline by Markov's inequality and charge failure to complete the block separately; the fit is not conditioned on completion.

For the time lower bound, reveal $p=1$ and take the fixed-affinity actual-material pair of Section~\ref{sec:converse}, separated by $O(\theta^2)$ in its knob. The same coupled-exponential product estimate gives one-turn squared Hellinger distance $O(\theta^4)$ before any detector delay. For each law, $\E e^{-T}\le \rho<1$ uniformly: $T$ contains a slow exponential with uniformly bounded rate. From the first $m=\lceil C_1(1+n)\rceil$ complete gaps a common deadline censor produces the elapsed observation, except possibly if all $m$ gaps fit by time $n$. That probability is at most $e^n\rho^m$ per law. By tensorization and data processing the elapsed total variation is therefore at most $C_2\sqrt{m}\,\theta^2+2e^n\rho^m$. Take $C_1$ large and then $n=c\theta^{-4}$ with $c$ small. For all sufficiently small $\theta$ this is below the $3/4$ required by two errors at most $1/8$. This argument does not take a fast-recovery limit of Theorem~\ref{thm:main}.

For the approximation statement, the coefficients of $1+E$ are nonnegative elementary symmetric functions of $\lambda_j^{-1}$. Equation~\eref{eq:threephases} gives a coefficient of order $\delta^j$ in degree $3+j$. A Taylor upper bound and a positive forward difference of order $4+k$ give the matching approximation bounds. This is an obstruction for fixed-degree fits, not for all estimators. The finite-family fit removes that bias at fixed widths. A cubic inferred from three values should therefore not be treated as an exact material law.

\section{A reference attaining the budget law}\label{sec:upper}
The upper bound combines a timestamp procedure with a tagged procedure and uses the less expensive one. The one-bit demodulation is an established asymmetric periodic-feature identity \cite{schellekens2022waves}; the relevant issue here is enforcing the pre-opening budget and retaining enough information about the material poles.

\subsection{A phase reference with an independent stopping clock}
Choose a frequency $\omega$ in a fixed small positive band. Draw a fresh uniform phase $U$ and set $v(t)=\sgn\cos(\omega t+U)$. At a fixed pair $(B,Y)$, averaging the phase gives
\begin{equation}\label{eq:phase}
\E_U\{v(B)e^{-i(\omega Y+U)}\}
=\frac2\pi e^{-i\omega(Y-B)}.
\end{equation}
The expectation is over a fresh dither; it is not conditional unbiasedness for every fixed observed seed. Reusing one phase across intervals is not covered by this argument.

For a finite positive $K$, draw independently $L\sim\Exp(\beta)$ and freeze the reference at its current sign at time $L$. Freezing makes no extra sign transition. Use the tag only if $Y\le L$, a condition determined by the reported timestamp and seed. Let $\omega_{\max}$ be the largest grid frequency and set
\begin{equation}\label{eq:beta}
\beta=\frac{\omega_{\max}}{\pi K},\qquad \rho=\gamma+\beta.
\end{equation}
Use $\beta=0,L=\infty$ when $K=\infty$. Uniform phase gives expected $\omega t/\pi$ sign changes by time $t$. The cost before $B\wedge L$ is therefore
\begin{equation}\label{eq:costupper}
\frac{\omega}{\pi(\gamma+\beta)}\le K,
\end{equation}
for every actual $\gamma$ and every past. Thus even an inaccurate pilot cannot violate the conditional budget.

Write $A_\rho(z)=\E e^{-zR_{B_\rho}}$, with $B_\rho\sim\Exp(\rho)$ independent of the renewal process. The qualified demodulated moment, after multiplication by $\pi/(2qa)$ when $qa>0$, is
\begin{equation}\label{eq:tiltedfeature}
\E\{e^{-\beta Y}e^{-i\omega R_B}\}
=\frac\gamma\rho A_\rho(\beta+i\omega).
\end{equation}
Weighting by $e^{-\beta B}$ changes the inspection rate to $\rho$, while weighting by $e^{-\beta R_B}$ shifts the residual frequency. Both operations are necessary. The second moment before multiplying by $\rho/\gamma$ is at most $C\gamma/(qa^2\rho)$, since qualification requires $B\le L$. After that multiplication it is at most $C\rho/(qa^2\gamma)$. Useful samples lose one power of the qualification fraction, rather than two.

\subsection{The residual transform and discrimination}
The classical double-Laplace residual identity \cite{godreche2001} gives, with the value at $z=\rho$ understood by continuity,
\begin{equation}\label{eq:residual}
\begin{aligned}
A_\rho(z)&=\frac{\rho[F_p(\rho)-F_p(z)]}
{(z-\rho)[1-F_p(\rho)]},\\
H(z):=\rho+(z-\rho)A_\rho(z)
&=c_\rho\frac{E(z)}{p+E(z)},\\
c_\rho&=\frac\rho{1-F_p(\rho)}.
\end{aligned}
\end{equation}
When $\rho$ stays in a sufficiently small fixed interval, $c_\rho$ stays in a fixed positive compact interval. Choose the frequency band and allowed $\beta$ within a common zero-free disk for $p+E$. If $K$ is so small that \eref{eq:beta} leaves this range, use timestamps alone: in that range $\gamma+qa^2\min(1,\gamma K)\asymp\gamma$ with a family-dependent constant.

Fit $H=cE/(p+E)$ while allowing $c$ to vary independently over its compact positive range. For two fits its crossed numerator is
\begin{equation}\label{eq:crossed}
P=c_1E_1(p_2+E_2)-c_2E_2(p_1+E_1).
\end{equation}
The finite analytic norm comparison controls $P,P'$ by a fixed grid of $H$ values at $z=\beta+i\omega$. It is uniform in the common $\beta$. At exact equality, the two fractions have the same zeros and multiplicities. Small circles about these zeros avoid their denominators. Logarithmic derivatives then control the power sums and $e$; a finite cover of the equality locus makes the bound uniform. Appendix~\ref{app:secants} provides details. Neither $p$, $c$, nor the individual colliding roots need be identified.

At fixed confidence the tagged estimator needs
\begin{equation}\label{eq:tagcount}
m_{\rm tag}\le C\theta^{-4}\frac\rho{qa^2\gamma}
\end{equation}
complete gaps. The timestamp estimator needs $m_{\rm time}\le C\theta^{-4}/\gamma$ (Appendix~\ref{app:clocks}). Mean registered gap is at most $C/\gamma$, so a fixed multiple of the corresponding mean total time leaves a small overrun probability by Markov's inequality. Analyze the predetermined first $m$ gaps without conditioning on their early completion, then charge overrun separately. Threshold the fitted discriminant at $-\theta^2/2$.

Since $\gamma/\rho\asymp\min(1,\gamma K)$ on the useful tagged branch, the better of the two times is comparable to \eref{eq:mainlaw}; replacing a maximum information contribution by their sum costs at most a factor two. If $q=0$, $a=0$, or $K=0$, use only timestamps and perform no division by those parameters. A pilot and independent low-frequency calibration block give the unknown-slow-$\gamma$ extension without changing the order or the budget.

\section{Information at reference boundaries}\label{sec:converse}
We prove the lower bound on the actual positive-width turn laws. An approximation by an ideal triangle over a growing horizon would not suffice when widths are fixed.

\subsection{A hard pair at the true material crossing}
In a nominal triangle let the forward and reverse rates on edge $i$ be $x_i+j$ and $x_i-j$, with $x_0=x_2=1$, $x_1=x$. In the chamber notation these are $r_i=x_i+j$ and $l_i=x_{i-1}-j$. Its invariant probabilities are uniform and its quarter discriminant is $(x-1)^2-3j^2$. Near $j_0=0.1$, $x_*=1+\sqrt3j_0$, choose $j=j(x)$ so that
\begin{equation}\label{eq:hardaffinity}
\sum_i\log\frac{x_i+j(x)}{x_i-j(x)}=\mathcal A_*.
\end{equation}
The implicit derivative exists, and the derivative of the discriminant with respect to $x$ is positive at $x_*$. The actual material discriminant is analytic in $x,\varepsilon,h$, including at the width axes through the transfer equation. The implicit function theorem therefore gives a true crossing $x_c(\varepsilon,h)$. Points $x_c\pm C_1\theta^2$ satisfy strict opposite margins in \eref{eq:discriminant}; their separation $d_x$ is comparable to $\theta^2$. They have identical widths, physical mobility, affinity, and electronics. We set $p=1$ for the lower bound.

Constant affinity fixes the quarter-twist domain \eref{eq:twist}. The form and mass inner products of the two materials compare by factors $e^{\pm C d_x}$, hence min--max gives this comparison simultaneously for all auxiliary $\lambda_j$. Couple the fast exponential sums in \eref{eq:product} with the same unit exponentials. Their displacement is at most $Cd_x$ times the tail itself. The first three exponentials supply a density $t^2 A(t)$ whose square root, extended by zero, has a uniformly bounded $L^2$ translation derivative. Coupling, smoothing, and an exponential tilt then give, for some fixed $\kappa>0$,
\begin{equation}\label{eq:weightedf}
\begin{aligned}
\int e^{\kappa t}(\sqrt{f_x(t)}-\sqrt{f_y(t)})^2dt&\le C d_x^2,\\
\int e^{\kappa t}f_i(t)dt&\le C.
\end{aligned}
\end{equation}
Here $f_i$ is the true turn density. Revealing all infinitely many latent exponential waits and adding their information costs would not prove this bound. Appendix~\ref{app:local} details the smoothing and renewal estimates.

\subsection{Localizing information at each clock change}
Use the unnormalized discrepancy
\begin{equation}\label{eq:rootdistance}
D(\mu,\nu)=\int(\sqrt{d\mu/d\xi}-\sqrt{d\nu/d\xi})^2d\xi.
\end{equation}
It applies also to restricted subprobability measures and contracts under projection. On probability measures it equals $2\Hsq$, with $\Hsq=1-\int\sqrt{d\mu\,d\nu}$.

Let $S$ be the last renewal before reopening, $A_0=B-S$ its age, and $X$ the spanning turn length. Thus $B=S+A_0$ and $Y=S+X$. With renewal potential $\nu_i=\delta_0^{\rm atom}+U_i(u)du$, the dominating joint kernel is
\begin{equation}\label{eq:renewalkernel}
\gamma e^{-\gamma(u+v)}\nu_i(du)\one_{0<v<t}\,dv\,f_i(t)dt.
\end{equation}
The initial atom is essential. This expression normalizes to one; it does not assert independence of $B$ and the residual. Uniform local renewal-mass and square-root-discrepancy bounds, together with \eref{eq:weightedf}, imply
\begin{equation}\label{eq:fullclockH}
D((B,Y)_x,(B,Y)_y)\le C d_x^2.
\end{equation}
The timestamp marginal alone satisfies $D(Y_x,Y_y)\le C\gamma d_x^2$.

For each reference boundary $\tau\ge0$, enlarge its crossing event to
\begin{equation}\label{eq:window}
W_\tau=\{u\le\tau+1,\ t\ge(\tau-u)_+\}.
\end{equation}
It includes both $\{B\le\tau<Y\}$ and $\{\tau\le Y\le\tau+1\}$. Splitting the square-root product in \eref{eq:renewalkernel} between its renewal and waiting factors yields
\begin{equation}\label{eq:boundarycharge}
D((S,A_0,X)_x,(S,A_0,X)_y;W_\tau)
\le C\gamma e^{-\gamma\tau}d_x^2.
\end{equation}
The factor $d_x^2$ is indispensable: bounding just the probability of straddling a boundary would lose the pole-separation exponent.

Fix a path after conditioning on a common past and its fresh seed. Near a boundary, or when a boundary lies between $B$ and $Y$, reveal $B$ for a lower-bound comparison. Sum \eref{eq:boundarycharge}. Elsewhere the bit is already determined by the observed $Y$, but the no-crossing cell still has a model-dependent mass. Bounding that mass, rather than replacing it by the full marginal, gives
\begin{equation}\label{eq:cleanbudget}
\begin{split}
&D((Y,\text{opening cell})_x,(Y,\text{opening cell})_y)\\
&\hspace{2em}\le C\gamma\Bigl(1+\sum_j e^{-\gamma\tau_j}\Bigr)d_x^2.
\end{split}
\end{equation}
Equation~\eref{eq:fullclockH} caps this by $Cd_x^2$. No minimum boundary spacing is needed. Locally finite infinite schedules follow by truncation. The no-crossing argument, including the density lower bound it needs, is in Appendix~\ref{app:local}.

\subsection{Noisy tags, adaptation, and a fixed elapsed horizon}
Conditioning at a fixed timestamp, a binary symmetric channel contracts the additional binary squared Hellinger information by at most $Ca^2$. For $a\le1/2$ this follows by rationalizing square roots of probabilities in $[1/4,3/4]$; for $a>1/2$ ordinary contraction suffices. Independent erasure multiplies that conditional contribution by $q$. The clean joint bound controls the conditional latch increment; the timestamp discrepancy remains and is $O(\gamma d_x^2)$. Averaging the clean bound over the seed using \eref{eq:budget}, and keeping the full-clock cap, bounds the additional noisy contribution by $Cqa^2 d_x^2\min\{1,\gamma(1+K)\}$. Since $\min\{1,\gamma(1+K)\}\le\gamma+\min\{1,\gamma K\}$ and $qa^2\le1$, the extra term of timestamp order is absorbed. With $d_x=O(\theta^2)$ the one-report discrepancy is at most
\begin{equation}\label{eq:onegap}
\Hsq_{\rm gap}\le
C\theta^4[\gamma+qa^2\min(1,\gamma K)].
\end{equation}
This holds after every common observed history, not after conditioning on a future schedule selected from the data.

Successive conditional-affinity integration bounds the affinity of an adaptive $m$-report transcript below by $(1-\eta)^m$, where $\eta$ is the right side of \eref{eq:onegap}. Write $S_m=\sum_{j=1}^mY_j$. The required covering event is $S_m>n$: the primitive block then contains the first unfinished gap as well as every completed report. Each $Y_j$ is at least its fresh independent $\Exp(\gamma)$ blind interval. Consequently
\[
\Pp(S_m\le n)\le\Pp\{\operatorname{Pois}(\gamma n)\ge m\}.
\]
For $m=\lceil C_2(1+\gamma n)\rceil$, a sufficiently large fixed $C_2$ makes undercoverage uniformly small. On coverage, a common censoring map keeps all reports at or before $n$ and their exact times, blanks the unfinished seed and tag, and retains terminal silence; on undercoverage it returns a dummy. Thus
\begin{equation}\label{eq:elapsedTV}
\TV(\text{record}_x,\text{record}_y)
\le C\sqrt{(1+\gamma n)\eta}+\epsilon_{\rm cov}.
\end{equation}
First shrink the existential $\theta_0$ in Theorem~\ref{thm:main} so that $\eta\le C\theta_0^4(\gamma_0+1)$ controls the additive $\eta$ term in $(1+\gamma n)\eta$. Then choose the lower time constant sufficiently small and the coverage allowance sufficiently small. The right side of \eref{eq:elapsedTV} is then less than $3/4$, which precludes two testing errors at most $1/8$. The full-clock cap \eref{eq:fullclockH} likewise proves $\Omega(\theta^{-4}/\gamma)$ when exact reopening times are given with every report. This completes the analytic converse. The exact supplied Lean endpoint for a countable table of finite plans is stated separately in Appendix~\ref{app:formal}.

\section{A separate experiment: a complete fixed-address movie}\label{sec:movie}
A Boolean observation is not specified by its alphabet alone. Consider now a stationary three-state continuous-time chain, with every real time in the closed interval $[0,T_0]$ observed through $\one_{\{X_t=0\}}$. The movie has the product measurable structure, and tests are measurable events; this is an exact continuous-time observation, not a fixed sampling grid. There is no turn detector, recovery interval, seed, or address change. Use $\xi$ for the small bias here to keep it distinct from the material discriminant $e$ and the target $\theta$.

Define the row generator by the six off-diagonal rates
\begin{equation}\label{eq:movieQ}
\begin{aligned}
(Q_{01},Q_{02},Q_{10})&=(1+\xi,1-\xi,1-\xi),\\
(Q_{12},Q_{20},Q_{21})&=(\zeta(1+\xi),1+\xi,\zeta(1-\xi)),
\end{aligned}
\end{equation}
and diagonal entries minus row sums. Let $C=(\xi,1)$, $R=(\xi,1-2\xi)$, and $E_0=(0,1)$. Start each at its own stationary distribution and denote its full Boolean movie law by $P_{C,0}^{T_0}$, etc. The rates in $R$ multiply both directions of the hidden $1\leftrightarrow2$ edge by the same positive factor. Thus $C,R$ have identical edge odds and cycle affinity; $E_0$ is the actual symmetric equilibrium.

\begin{proposition}[Supplied source statements: B347/B349]\label{prop:movie}
For $0<\xi\le1/10$ and $T_0>0$,
\begin{equation}\label{eq:movie6}
\begin{split}
\KL(P_{C,0}^{T_0}\Vert P_{R,0}^{T_0})
\le{}&6144\xi^6\\
&+(1+2T_0)\frac{5720^2}{(9/10)(3/10)}\xi^6.
\end{split}
\end{equation}
For $0<\xi\le1/10$ and $T_0\ge0$,
\begin{equation}\label{eq:movie4}
\KL(P_{C,0}^{T_0}\Vert P_{E_0,0}^{T_0})
\le(1+2T_0)\frac{110^2}{4/5}\xi^4.
\end{equation}
\end{proposition}

These are directed upper bounds on relative entropy. They assert neither equality of laws nor sharp leading constants, and do not reverse the KL arguments. The exact native endpoints and evidence state are recorded in Section~\ref{sec:verification} and the proof map. The construction uses rate-six uniformization, sums over all true internal counts, and then forgets labels and internal ticks. Its observation retains both time zero and $T_0$, including the stationary first residual spell. There is no tick-count cap or supplied renewal-divergence assumption in the statement.

For interpretation, direct expansion of the generator gives
\begin{equation}\label{eq:moviedisc}
\begin{aligned}
\det(zI-Q)&=z[z^2+2(2+\zeta)z+(1+2\zeta)(3+\xi^2)],\\
\Delta(\xi,\zeta)&=(\zeta-1)^2-(2\zeta+1)\xi^2.
\end{aligned}
\end{equation}
Here $\Delta$ is the squared half-difference of the nonstationary eigenvalues, one quarter of the quadratic discriminant. Hence $C$ has poles $-3\pm i\sqrt3\xi$, $R$ has two distinct real poles with $\Delta_R=\xi^2(1+4\xi)$, and $E_0$ has a semisimple repeated pole $-3$. The equilibrium degeneracy is not a driven defective crossing.

Analytically, Pinsker's inequality and binary testing imply necessary time orders $\Omega(\xi^{-6})$ for this same-odds pair and $\Omega(\xi^{-4})$ for the equilibrium pair, at fixed nontrivial error as $\xi\downarrow0$. Those deductions are consequences of the displayed bounds, not matching upper theorems encoded in them. Amann, Schmiedl, and Seifert already used on/off waiting laws to identify four rate combinations and a region of complex eigenvalues from this kind of three-state coarse observation \cite{amann2010}; Wu and Jia give a broader sufficient-statistic treatment of complete coarse trajectories \cite{wu2025}. The specific content used here is the quantitative closeness of the named controls on the entire stationary movie.

No bound in this section transfers to a raw binary movie of the positive-width diffusion. A nondegenerate diffusion can recross a sharp chamber boundary infinitely often after a hit, whereas a finite chain makes finitely many jumps on a finite interval. Nor does a complete fixed-address chain movie contain the same data as an unsigned-turn timestamp record. The two statements price different experiments.

\section{Verification scope, limitations, and research roles}\label{sec:verification}
\subsection{Three different forms of evidence}
Theorem~\ref{thm:main}, Propositions~\ref{prop:clocks}--\ref{prop:turns}, and their material, analytic-family, density, and estimator arguments are \emph{analytic proofs reconstructed from retained research}. They are not certified in full by the finite historical Lean collation. Proposition~\ref{prop:movie} transcribes two supplied Lean source statements whose exact revisions have saved producer checks in the case-owned archive. The separately supplied native adaptive endpoint has saved internal verification records and establishes the delimited lower implication transcribed in Appendix~\ref{app:formal}.

The compact movie ZIP pins Lean 4.36.0 and Mathlib commit \texttt{fc4f59e5}\ldots. It supplies source and separate Challenge/Solution roles, not its own saved compiler or axiom outputs. The AbPh Lean case includes a producer verification receipt, native axiom output and module checks. All 82 sources named in that receipt's source map, including both native endpoints, match the compact ZIP and the case-owned proof bytes. The receiver checked this match; it did not replay the proofs. The configured Comparator was not run here, and the Challenge holes are outside the Solution closure.

The adaptive review package uses the same Mathlib pin and Lean 4.36.0. It supplies saved compile, kernel, standard-axiom, normalized-signature, and selected model-readback receipts. The inspected signatures agree between the native and role statements, and the supplied checksum list matches its files. It is a \emph{source-reference package}: six hashed predecessor archives needed for a full replay are not included. Direct readback from the case-owned native proofs does identify the exact imported budget and the realization and martingale predicates used in Appendix~\ref{app:formal}, without making the compact ZIP self-contained. In particular, this inspection cannot certify identification of that native physical model with every material recipe allowed in Theorem~\ref{thm:main}. Its recorded checks also do not establish the uniform analytic upper, continuous dither, arbitrary locally finite encoders, or unknown-recovery adaptation.

The older collation records 50 verification and 49 extension modules under Lean 4.35.0-rc4, with a DRE15 source baseline despite its DRE16 tip label. Its checks are producer records, not a local cold replay. Those finite algebraic and discrete-model results are historical evidence for specific lemmas, including transform algebra and finite kernels. They do not check the present continuum or minimax theorem. We performed no Lean build, new formalization, public submission, or Comparator run. No combined cold acceptance or independent scientific endorsement is asserted.

The accompanying claim-to-source and claim-to-proof maps give printed labels, exact declarations, pins, archive hashes, and unresolved access boundaries. Historical numerical outputs are identified as diagnostics and are not used as theorem hypotheses or certified spectral enclosures. The figures in this article are schematic or evaluations of the stated rate expression; they report no new empirical experiment.

\subsection{Limits that affect the conclusion}
The principal restriction is the known finite smooth shape recipe. The finite-grid Lipschitz argument would fail for unrestricted functional nuisance parameters. Its constants may be too large for a practical instrument; this paper prices observation time, not computation of a global fit, timing precision, fabrication, or reference energy. The ideal exact-time and exact-seed experiment is not a finite-resolution hardware guarantee or a total-bit communication bound. Completed turns are identified upstream of all modeled losses. An unknown internal loss channel, false pulses, detector jitter, or a reference retaining private opening times from previous intervals changes the experiment.

The lower law concerns a conditional expected boundary budget. It does not prove the same achievable interpolation for a hard number of changes on every run. The comparison with fixed delay applies only for $\tau\ge C_0\log(\mathrm e/\theta)$. Widths and slow units are supplied here. A uniform deterministic deadline for every unknown $\gamma>0$ is impossible. At fixed widths, the sufficient statistical fit is to the actual family; the ideal-triangle approximation must not silently replace it.

Substantial other branches of the lineage are preserved in the deferred-findings note: qualitative mobility activation, spectral inverse problems, local current probes, static color readouts, address-switching tradeoffs, and thermodynamic calibration. They use different interventions, preparations, or observation alphabets. Combining their advantages into one instrument would require new arguments. Proposed extensions are listed separately and are not conclusions of this draft.

\subsection{Authorship and AI contribution}
Mark Gladden directed the AbPh research programme, commissioned and curated this lineage, set its research and review objectives, and selected the work for manuscript preparation. AI systems made substantive contributions to conjectures, mathematical derivations and proof drafts, literature analysis, computational checks, formal proof development, criticism, and the present manuscript synthesis. AI systems also performed the second scientific, literature and statement-scope review underlying this private revision. The provided records document iterative AI-assisted research and scoped formal checks; they do not establish that Mark independently rederived every argument or that AI review replaced external peer review. Mark is the responsible named author and will determine any further revision or eventual submission. This private draft incorporates statement-fidelity readback. It has not received external peer review.

\paragraph{Availability.} The private accompanying package contains editable sources, bibliography, figure code, maps, source-access notes, and the unchanged supplied evidence archives. No public availability of private predecessor sources is implied.

\appendix
\section{Material spectrum and uniform turn smoothing}\label{app:material}
This appendix records the analytic material reduction used in the paper. The small-width limit is a proof device; the inference theorem applies to every positive width in the resulting fixed box.

\subsection{Transfer equations and the slow cluster}
In a chamber, use state $(u,Avu')$, where $v$ is the appropriate positive multiple of $w_i$. The coefficient matrix has upper-right entry $\varepsilon/v$ and lower-left entry $sv$. In a gate rescaled to $[0,1]$, those entries are
\begin{equation}\label{eq:gatecoeff}
\frac{\varepsilon h+(1-\varepsilon h)\psi(y)}{v},
\qquad shv.
\end{equation}
The local factors relating $v$ across the three chambers are positive analytic functions of the six rates. Picard series consequently make the complete transfer matrix entire in $s$ and real-analytic in the rate and width parameters on a neighborhood of the compact box, including $\varepsilon=0$ or $h=0$. The spatial bumps need only be smooth. The width axes are analytic limits, not elliptic devices.

At $(\varepsilon,h)=(0,0)$ the equations reduce to the triangle with rates $r_i,l_i$. If $S=-\tr Q$, $D_0$ is the nonzero quadratic coefficient of $\det(sI-Q)$, and $A_0=\prod r_i+\prod l_i$, then
\begin{equation}\label{eq:limitcubic}
E_0(s)=\frac{s(s^2+Ss+D_0)}{A_0}.
\end{equation}
Uniform convergence on each fixed complex disk is $O(\varepsilon+h)$, also for derivatives on smaller disks. Choose a contour outside all three triangle roots and uniformly away from them. Rouch\'e's theorem counts exactly three nearby material roots, including the simple stationary root. Contour power sums give the discriminant perturbation $O(\delta)$ without separating a repeated pair.

One must also exclude slow roots arriving at large imaginary part. Let $\varrho$ be the stationary density and $j$ its constant current. The finite linear current/normalization equations for this recipe give uniform bounds on $j$, on $\varrho$ in each chamber, and on $\int(A\varrho)^{-1}$. For a normalized complex eigenfunction,
\begin{equation}\label{eq:verticalbound}
-\Rea z=\int A\varrho|u'|^2=:\mathcal E,
\qquad |\Ima z|\le C(\sqrt{\mathcal E}+\mathcal E).
\end{equation}
Indeed the antisymmetric term is bounded by $|j|\norm{u}_\infty\int|u'|$, while Cauchy--Schwarz bounds the last integral by $C\sqrt{\mathcal E}$ and normalization gives $\norm{u}_\infty\le1+C\sqrt{\mathcal E}$. Every eigenvalue with bounded decay rate therefore lies in a fixed disk. The transfer argument in that disk excludes other roots with comparably small real decay. This establishes the actual slow cluster uniformly. Chamber averaging has established antecedents \cite{bobrowski2017}; here the determinant and numerical-range bounds supply the particular spectral statement needed at fixed positive widths.

\subsection{The quarter-twist product}
At the boundary multiplier $\kappa=i\sqrt d$, integration by parts in $L^2(v\,dx)$ gives the positive form for $-\mathcal L$ in Section~\ref{sec:determinant}. The boundary contribution cancels precisely because $|\kappa|^2v(P)=v(0)$. In Sturm--Liouville notation the coefficients are $r_{\rm SL}=v$, $p_{\rm SL}=Av$, $q_{\rm SL}=0$. For the state $(u,p_{\rm SL}u')$, the coupled boundary condition is
\[
\binom{u(P)}{p_{\rm SL}(P)u'(P)}
=i\begin{pmatrix}\sqrt d&0\\0&1/\sqrt d\end{pmatrix}
\binom{u(0)}{p_{\rm SL}(0)u'(0)}.
\]
The real matrix has determinant one. At each positive width the regularity and positivity hypotheses of Gesztesy--Kirsten, Hypothesis~3.1 and Theorem~3.3(ii), therefore apply \cite{gesztesy2019}. Their Theorem~3.4(ii) relates the coupled characteristic and Fredholm determinants. The width-uniform estimates below remain separate material estimates.

The characteristic equation is $\tr M(s)=0$. For each fixed positive-width device, scaling the flux coordinate by $\sqrt{|s|}$ bounds the transfer by $C_{\rm device}\exp(C_{\rm device}\sqrt{|s|})$. Thus its entire characteristic function has order at most $1/2$. Its nonzero zeros are $-\lambda_j$, and regular self-adjoint theory gives summable inverse rates. Hadamard factorization, normalized at zero, gives \eref{eq:product}.

For the lower bound on $\lambda_1$, the identity $u(P)=\kappa u(0)$ and $|\kappa-1|\ge1$ control $|u(0)|$ by $\int|u'|$. Bounded integrated weighted resistance then controls the full $L^2(v)$ norm by the form energy. Three trial functions, independently constant on the chambers and linear in scale through the gates, give $\lambda_3\le C$.

Now impose zero values at the three chamber centers. This is a form restriction of codimension three. On each resulting killed center-to-center interval, chamber points are only $O(\varepsilon)$ away in scale from a killed endpoint, while the gate has mass $O(h)$ and bounded Green diagonal. The cut inverse trace is $O(\delta)$. Interlacing bounds $\sum_{j>3}\lambda_j^{-1}$ by that trace. Conversely, finitely many sine trial functions supported within a chamber give $\lambda_{3+k}\le C_k/\varepsilon$. Trial functions in a fixed fractional gate subinterval where $\psi$ is bounded below give $\lambda_{3+k}\le C_k/h$. Combining the two bounds yields $\lambda_{3+k}\le C_k'/\delta$. The inverse-trace upper implies the reverse order bound for each such fixed index, and $\lambda_4^{-1}$ gives the lower trace bound in \eref{eq:threephases}.

\subsection{The sharp fixed-degree error}
Write $1+E(s)=\sum c_m s^m$. Factoring out the first three spectral terms bounds the degree-$j$ coefficient of the remaining product by $(C\delta)^j/j!$. Conversely choose the first $3+j$ inverse rates in the elementary symmetric sum. Thus $c_{3+j}\asymp_j\delta^j$ for each fixed $j\ge1$. Taylor truncation proves the disk upper bound at degree $3+k$. A forward difference of order $4+k$ at equispaced points of a positive interval annihilates every degree-$(3+k)$ polynomial, while coefficient positivity gives a lower bound proportional to $c_{4+k}$. This proves the approximation statement of Proposition~\ref{prop:turns}. Its constants can grow rapidly with $k$; it is not a uniform high-degree numerical recommendation.

\section{Analytic secants and stability}\label{app:secants}
This argument compares two norms of the \emph{same analytic function family}. It is stronger than inferring Lipschitz stability from identifiability. General finite-dimensional analytic uniqueness yields a H\"older modulus under broad conditions, as in C\^arstea's Theorem 3.1 and Remark 3.2 \cite{carstea2026}; preservation of a suitable Lipschitz inverse by finitely many measurements is a separate established principle \cite{alberti2022}.

\begin{lemma}[Analytic norm comparison]\label{lem:secants}
Let $t$ range over a compact real parameter box, and let $B_t(z)$ be entire in $z$ and jointly real-analytic in $t$ on a neighborhood of that box, locally uniformly on complex disks. Fix a nontrivial real segment $I$ and a circle surrounding the compact disk of interest. There is a constant $C$ such that
\begin{equation}\label{eq:normlemma}
\int_{|z|=R}|B_t(z)|^2|dz|
\le C\int_I|B_t(s)|^2ds.
\end{equation}
The same assertion holds for a common shifted vertical segment $\beta+iI$, with $\beta$ in a compact interval included as an analytic parameter.
\end{lemma}
\begin{proof}
Call the two integrals $V(t)$ and $U(t)$. Compact integration of their analytic parameter extensions makes both real analytic. The holomorphic identity theorem gives $U=0$ only when $B_t$ is identically zero, and then $V=0$ as well. If $V/U$ were unbounded, a limit point of the semianalytic graph $U=rV$, $r>0$, $V>0$ would have $r=0$. Analytic curve selection supplies an arc, analytic at its endpoint after reparameterization, approaching that point from within the graph. This uses standard local analytic-set theory; see the semianalytic and rectilinearization framework in Bierstone--Milman \cite{bierstone1988}.

Along this arc there is a first finite nonzero coefficient
\begin{equation}\label{eq:arc}
B_{t(b)}(z)=b^mB_*(z)+O(b^{m+1})
\end{equation}
locally uniformly on a disk containing both sampling sets. Otherwise analyticity would make the function vanish along the arc, contradicting $V>0$. The holomorphic function $B_*$ is not identically zero, so both integrals have positive leading coefficients of order $b^{2m}$. Their ratio cannot tend to zero or infinity, a contradiction. With a moving segment, its limiting segment is still nontrivial; the first coefficient restricted to it remains nonzero. The same argument applies.
\end{proof}

Cauchy bounds on a larger circle control $B,B'$ on a smaller disk by $\norm{B}_{L^2(I)}$. If a grid has mesh radius $h_g$, then
\begin{equation}\label{eq:gridded}
\sup_I|B|\le\max_{\mathcal G}|B|+C h_g\norm{B}_{L^2(I)}.
\end{equation}
Use $\norm{B}_{L^2(I)}\le |I|^{1/2}\sup_I|B|$ and choose $h_g$ small enough to absorb the second term. This proves the finite-grid comparison used in the paper, uniformly over a common compact range of $\beta$. Neither a practically small grid nor a calculated constant is supplied by the argument.

For $E_1/p_1-E_2/p_2$, a fixed common contour isolates the slow cluster and is uniformly separated from its zeros. Subtracting logarithmic derivatives and applying \eref{eq:powersums} bounds the difference of discriminants linearly by the observation discrepancy. The bounded positive transforms $F_p=p/(p+E)$ and $E/p$ are Lipschitz equivalent on the positive observation interval.

For the meromorphic feature $H=cE/(p+E)$, one should not assume that a single large contour avoids all possible denominator zeros. Instead use the entire crossed numerator \eref{eq:crossed}. At an exact pair of equal curves, a zero of $E_1$ forces a zero of $E_2$, since $p_i>0$ and $c_i>0$. Local equality of the fractions then gives equal multiplicities. Draw disjoint small circles about the distinct slow zeros, using one circle for a repeated root; their closed disks avoid both denominators. The fractions are nonzero on their boundaries. These facts persist near the model pair. The crossed-numerator bound controls the difference of fractions and their derivatives there, hence their first two root power sums. A finite cover of the compact equality locus gives a uniform local discriminant constant. Outside these neighborhoods, the observation discrepancy has a positive compact minimum while both discriminants are bounded. This proves the global estimate.

The proof applies with $c$ an independent positive compact nuisance and with the shifted complex grid used after stopping the phase reference. It recovers the pole-sign functional without reconstructing every parameter. It does not give Lipschitz recovery of individual roots at collision or stable recovery of an unbounded spectrum from finitely many noisy data.

\section{Timestamp inversion and recovery calibration}\label{app:clocks}
\subsection{Exponential recovery: inversion and upper bound}
For this appendix write $F=F_p$. An eligible interval is missed while the detector remains blind with weight $e^{-\gamma X}$. The memoryless property of $B$ gives the exact registered-gap transform and mean
\begin{equation}\label{eq:psiformula}
\Psi(s)=\frac{F(s)-F(s+\gamma)}{1-F(s+\gamma)},
\qquad \E Y=\frac{\mu}{1-F(\gamma)},\quad\mu=\E X.
\end{equation}
Consequently
\begin{equation}\label{eq:scalarproduct}
1-F(s)=\prod_{j\ge0}[1-\Psi(s+j\gamma)].
\end{equation}
The finite product differs by the terminal factor $1-F(s+(J+1)\gamma)$; this factor must not be set to one before estimating the truncation error.

The three smoothing factors give, for $s\ge1$ and slow $\gamma$,
\begin{equation}\label{eq:psitail}
\Psi(s)\le C\gamma(1+s)^{-4},\qquad F(s)\le C(1+s)^{-3}.
\end{equation}
Use the same $m$ gaps to estimate $\Psi(s+j\gamma)$ at all grid points. Product telescoping, with factors in $[0,1]$, bounds the mean absolute sampling error by
\begin{equation}\label{eq:sumvariance}
\frac1{\sqrt m}\sum_{j=0}^J\sqrt{\Psi(2s+2j\gamma)}
\le\frac C{\sqrt{m\gamma}}.
\end{equation}
There is no independence assumption across frequencies. A truncation with $J\gamma\ge C\theta^{-2/3}$ has bias at most $c\theta^2$. Taking $m=C\theta^{-4}/\gamma$ and using the finite discriminant grid proves the timestamp upper. The mean gap in \eref{eq:psiformula} is $O(1/\gamma)$ uniformly in $p\ge p_*$; charging a fixed-horizon overrun yields \eref{eq:timeonly}.

\subsection{Why a timestamp gap loses another power of \texorpdfstring{$\gamma$}{gamma}}
On the constant-affinity hard arc let $f_x$ be the unthinned turn density and $U_x$ its renewal density. The density of $Y$ is
\begin{equation}\label{eq:gdensity}
\begin{aligned}
g_x(t)&=\gamma e^{-\gamma t}h_x(t),\\
h_x&=(\delta_0^{\rm atom}+U_x)*v_x,\\
v_x(t)&=\frac{e^{\gamma t}-1}{\gamma}f_x(t).
\end{aligned}
\end{equation}
Three-phase Fourier decay, the uniform gap away from the zero renewal pole, and differentiation along the hard arc give
\begin{equation}\label{eq:renewaldecay}
U_x(t)=\mu_x^{-1}+O(e^{-bt}),\qquad
\partial_x[U_x(t)-\mu_x^{-1}]=O(e^{-bt}).
\end{equation}
Here is the differentiated-transform step. The constant-affinity arc fixes $\kappa$. At a quarter-twist eigenvalue the real monodromy has the distinct multipliers $i\sqrt d$ and $-i\sqrt d$; the auxiliary self-adjoint eigenvalue is therefore simple. Its analytic dependence and the relative form comparison in Section~\ref{sec:converse} give $|\partial_x\log\lambda_j|\le C$ for every $j$. On a sufficiently small fixed shifted line,
\[
\left|\partial_x\log\Phi_x(s)\right|
\le C|s|\sum_j\lambda_j^{-1}\le C'|s|.
\]
The first three factors give $\Phi_x(-b+iy)=O((1+|y|)^{-3})$; all remaining factors are uniformly bounded by their convergent tilted product. Hence $\partial_x\Phi_x(-b+iy)=O((1+|y|)^{-2})$, an integrable bound. The first slow exponential supplies uniform nonlattice separation away from zero, while the positive mean isolates the simple renewal pole near zero. Shrinking the strip if needed, shift the inversion contour past the simple pole of $\Phi_x/(1-\Phi_x)$. Its residue contributes $1/\mu_x$; the remaining shifted-line integral and its parameter derivative give \eref{eq:renewaldecay}. This is the differentiated product argument, not an information sum over infinitely many observed phases. The same undifferentiated estimates apply to geometric retention with $p\ge p_*$.

The large-time limit of $h_x$ is
\begin{equation}\label{eq:hcancellation}
a_x=\frac1{\mu_x}\int_0^\infty v_x(t)dt=1+O(\gamma),
\qquad \partial_xa_x=O(\gamma).
\end{equation}
The leading mean cancels between numerator and denominator. The same shifted-line inversion without the renewal denominator gives $|f_x(t)|+|\partial_x f_x(t)|\le Ce^{-bt}$. Reduce $\gamma_0$ relative to $b$; then $v_x$ and $\partial_xv_x$ decay uniformly exponentially. In fact,
\[
\begin{aligned}
h_x(t)-a_x={}&v_x(t)+[(U_x-\mu_x^{-1})*v_x](t)\\
&-\mu_x^{-1}\int_t^\infty v_x(r)\,dr.
\end{aligned}
\]
Differentiate this identity and use \eref{eq:renewaldecay}. Convolution of the exponential bounds gives again exponential decay with a slightly smaller exponent $b'>0$. Since $\partial_xa_x=O(\gamma)$, this gives $|h_x(t)-h_y(t)|\le C|x-y|(\gamma+e^{-b't})$. On $t\ge1$, the $h_i$ have a uniform positive lower bound by compact positivity and their limits. Rationalizing the square-root difference and integrating against $\gamma e^{-\gamma t}$ gives a contribution at most $C\gamma|x-y|^2$. On $t\le1$, where this lower bound is unavailable, reveal the finite sequence of contributing waits only for the comparison. Its final-success factor is at most $\gamma$, and exponentially damped tensor bounds sum as $\sum k^2r^{k-1}<\infty$ for a uniform $r<1$. The smoothed single-turn bound gives the same order. Therefore
\begin{equation}\label{eq:timestampH}
\Hsq(\Law_xY,\Law_yY)\le C\gamma|x-y|^2.
\end{equation}
With $|x-y|\asymp\theta^2$ and only $O(\gamma n)$ reports, the censored-block argument proves the timestamp lower. This cancellation in the true density, not the mean alone, accounts for the extra power of blindness.

\subsection{Unknown slow recovery}
The algorithm is given a horizon and the recipe, but need not be given $\gamma$. A sufficiently large constant number of pilot gaps brackets it: $\E Y=\gamma^{-1}+O(1)$ and $\Var Y\le C\gamma^{-2}$, so the reciprocal sample mean $g$ has $k=\gamma/g\in[1/2,2]$ with arbitrarily high fixed confidence after choosing constants. Its expected time is $O(1/\gamma)$.

Put $D(s)=E(s)/s$, with the removable value at zero, and scale $s=gu$. Direct substitution into \eref{eq:psiformula} gives
\begin{equation}\label{eq:protectedpole}
\begin{aligned}
\Psi(gu)&=\frac{N(u)}{(u+k)M(u)},\\
N(u)&=pk\int_0^1E'(g(u+vk))dv,\\
M(u)&=[p+E(gu)]D(g(u+k)).
\end{aligned}
\end{equation}
This is an analytic compact family down to $g=0$, where the curve is $k/(u+k)$. On a fixed disk, $N$ and $M$ stay nonzero for sufficiently small $g$. The pole at $-k$ is a protected \emph{detector} pole. For two fits at the same scale, the entire crossed numerator evaluated at $-k_1$ is a nonzero uniformly bounded factor times $k_2-k_1$. Appendix~\ref{app:secants} therefore bounds $|k_1-k_2|$ by positive-axis feature discrepancy. A fresh block of $C\theta^{-4}$ gaps estimates $\gamma$ to relative error $c\theta^2$.

For timestamp inversion, perturbing the spacing in \eref{eq:scalarproduct} costs at most $C|\gamma'-\gamma|/\gamma$. One may use $|\Psi'(u)|\le C\gamma(1+u)^{-5}$ for $u\ge1$ and sum the grid perturbations. On the fixed positive feature interval below $1$, the denominator in \eref{eq:psiformula} is bounded away from zero and the numerator and its derivative are $O(\gamma)$, giving the same bound with a changed constant. Truncate the tail using the smaller of the comparable rates. For the tagged branch, $\beta$ and the selection $Y\le L$ are unchanged, while $\rho/\gamma$ and \eref{eq:residual} change by at most the required $O(\theta^2)$ amount. The independent nuisance $c$ need not equal a calibrated estimate. The calibration sample fits within either final sample budget.

All blocks seek predetermined sample numbers conditional on the past, use fresh data, and stop at the supplied horizon, charging failure to complete as error. The good-pilot event, calibration, sampling and deadline errors receive separate fixed allowances summing to $1/8$. The cutoff choice \eref{eq:beta} satisfies the reference budget even on bad-pilot histories. This proves a single procedure's slice-wise guarantee without assuming a finite horizon that works for all $\gamma>0$.

\subsection{A long deterministic blind interval}
For a fixed duration $\tau$, $Y=\tau+R_\tau$ and
\begin{equation}\label{eq:detresidual}
\begin{aligned}
q_\tau(r)&=f(\tau+r)+\int_0^\tau U(\tau-v)f(v+r)dv,\\
q_\infty(r)&=\frac{\Pp(X>r)}{\mu}.
\end{aligned}
\end{equation}
Uniform renewal convergence gives
\begin{equation}\label{eq:residualconv}
|q_\tau(r)-q_\infty(r)|\le Ce^{-b'(\tau+r)}.
\end{equation}
The equilibrium residual transform obeys
\begin{equation}\label{eq:equilibriumresidual}
s\widehat q_\infty(s)=\frac{1-F(s)}\mu
=\frac{E(s)}{\mu[p+E(s)]}.
\end{equation}
The crossed-numerator and local root-contour argument in Appendix~\ref{app:secants} applies to this meromorphic curve as well. Thus the residual retains the discriminant with uniform Lipschitz stability.

For $\tau\ge C_0\log(\mathrm e/\theta)$, its transient bias is sufficiently small. Since $q_\tau$ is uniformly positive near zero, the minimum of $C\theta^{-2}$ gaps estimates the support edge $\tau$ to $c\theta^2$ with high fixed probability. Subtract that estimate from fresh gaps, clipping negative residuals to zero. Positive Laplace features are uniformly Lipschitz in this shift. Fit the equilibrium residual family with $C\theta^{-4}$ gaps and charge the mean completion time $C(1+\tau)\theta^{-4}$.

For the lower, simultaneous multiplicative comparison of the auxiliary rates couples $T_x,T_y$ within $e^{\pm C|x-y|}$. A sum containing one exponential of bounded rate has hazard bounded above by that rate. The equilibrium residual densities therefore have squared Hellinger distance at most $C|x-y|^2$, using their exponential tails and comparable means. Equation~\eref{eq:residualconv} transfers this to finite $\tau$ with error at most $c\theta^4$ once $C_0$ is large enough. At most $\lfloor n/\tau\rfloor+1$ gaps cover the censored record. Tensorization proves the matching lower in \eref{eq:detdelay}. This argument does not discard a fixed nonvanishing transient at intermediate $\tau$.

\section{Weighted local information estimates}\label{app:local}
We give details of the two estimates on which the adaptive lower bound depends: control of infinitely many unreported turns, and control of the mass of the no-crossing cell. Throughout this appendix $d_x=|x-y|$ on the fixed-affinity hard arc, $p=1$, and constants are uniform in the sufficiently small positive widths.

\subsection{Exponential tilting and smoothing}
Let $T_i=X_i+W_i$, where $X_i$ is the sum of the first three exponential terms of \eref{eq:product}. Their rates lie in a fixed positive interval. On the positive half-line the density of $X_i$ has the form $t^2A_i(t)$, with $A_i(t)\le Ce^{-ct}$ and $|A_i'(t)|\le CA_i(t)$. Its square root extended by zero has bounded $L^2$ derivative, since $t\sqrt{A_i(t)}$ is continuous at zero. Translation by $u$ therefore changes the square-root density by at most $C|u|$ in $L^2$.

At the two materials, corresponding spectral rates differ by a factor at most $e^{Cd_x}$. Coupling their tails using common unit exponentials gives $|W_x-W_y|\le Cd_xW_x$ after adjusting constants and $\E W_x^2\le C\delta^2$. The three-rate product laws differ by squared Hellinger distance $O(d_x^2)$. Apply translation control conditionally on the coupled tails, then marginalize, to obtain the unweighted version of \eref{eq:weightedf}.

For a small exponential tilt $\kappa$, subtract $\kappa$ from each rate. The normalization is $M_i=\prod_j(1-\kappa/\lambda_{i,j})^{-1}$. Its logarithmic difference is $O(d_x)$, since differentiating one factor with respect to log rate costs at most $C\kappa/\lambda_{i,j}$ and the inverse trace is bounded. The shifted first three rates remain in a compact positive interval; the shifted tails retain bounded second moment. Repeating the same smoothing argument and controlling $\sqrt{M_i}$ proves \eref{eq:weightedf}. Infinite sums follow by convergence of the exponential sums and their tilted products, rather than by summing infinitely many latent score divergences.

\subsection{A local bound for the renewal measure}
On each unit interval the renewal measure $\nu_i=\delta_0^{\rm atom}+\sum_{k\ge1}f_i^{*k}(u)du$ has mass at most $C$, and
\begin{equation}\label{eq:localrenewal}
D(\nu_x,\nu_y;[j,j+1])\le Cd_x^2\qquad(j\ge0).
\end{equation}
For $u\ge1$, the differentiated renewal estimate \eref{eq:renewaldecay}, positivity on compact subintervals, and the positive limiting renewal density give the bound. Near zero the atom is identical and contributes no discrepancy, but the continuous renewal density need not have a positive lower bound. Instead reveal the renewal count $k$ and all its positive waits on the restricted event that their total is at most one. Insert $e^{1-\sum t_j}\ge1$ there. The damped square-root densities $e^{-t/2}\sqrt{f_i(t)}$ have squared norms $F_i(1)\le r<1$. Tensor telescoping and \eref{eq:weightedf} give a summable majorant
\begin{equation}\label{eq:dampedsum}
Cd_x^2\sum_{k\ge1}k^2r^{k-1}.
\end{equation}
Projection contracts the discrepancy, proving the claim below one as well. The same damping proves the local mass bound. An interval straddling one is covered by two such bounds.

The joint kernel \eref{eq:renewalkernel} can also be checked by normalization. Set $w_i=1-F_i(\gamma)$. The factor $w_i e^{-\gamma u}\nu_i(du)$ has total mass one, as does $\gamma e^{-\gamma v}\one_{0<v<t}f_i(t)dvdt/w_i$. Their product is \eref{eq:renewalkernel}. This factorization concerns the last-renewal coordinate and the spanning age/length coordinates, not $B$ and $R_B$.

Split a square-root product difference by changing $\nu$ first and $f$ second; its square is at most twice the sum of the two resulting squares. Integrating $v$ up to $t$ costs at most $t$. The weighted waiting-density estimates and \eref{eq:localrenewal}, summed with $\gamma e^{-\gamma u}$ over unit intervals, give \eref{eq:fullclockH}.

For $W_\tau$ the same calculation restricts $u\le\tau+1$ and $t\ge(\tau-u)_+$. Weighted tails bound the $t$ integrals by $Ce^{-b(\tau-u)_+}$, or by $Cd_x^2e^{-b(\tau-u)_+}$ for their discrepancy. With $\gamma_0<b/2$, summing over the $u$ intervals yields $Ce^{-\gamma\tau}$. The leading $\gamma$ in the kernel then proves \eref{eq:boundarycharge}. The atom at $u=0$ obeys the same estimate and is retained.

\subsection{The no-crossing density cannot be discarded}
For a fixed reference path, first cover the timestamp windows $[\tau_j,\tau_j+1]$ by \eref{eq:boundarycharge}. Off those windows, reveal the exact opening on the event that any boundary lies in $(B,Y]$, and charge the same bound again. Write $g_i(y)$ for the full timestamp density and $h_i(y)$ for the crossing subdensity outside the windows. The remaining cell has density $k_i=g_i-h_i$.

If no boundary precedes $y$, $k_i=g_i$. Otherwise $y$ is at least one unit beyond the last boundary. For deterministic opening $b$, the residual density is
\begin{equation}\label{eq:qb}
q_b(r)=f(b+r)+\int_0^bU(b-v)f(v+r)dv.
\end{equation}
It is bounded above by $Ce^{-b_0r}$, uniformly in $b$. It is bounded below by a positive constant on $1/4\le r\le1/2$: on a bounded range of $b$ this follows from the first term, three-phase smoothing, and a sufficiently small fixed fast-tail mean; for large $b$ it follows from positive renewal density or its uniform equilibrium limit. Hence
\begin{equation}\label{eq:nocrosslower}
g_i(y)\le C\gamma e^{-\gamma y},\qquad
k_i(y)\ge c\gamma e^{-\gamma y}
\end{equation}
in this part of the record. For the second inequality, restrict the residual to $[1/4,1/2]$, so that $b=y-r$ lies after the last boundary. No transition occurs between opening and the observed report on these trajectories.

Where $k_i\ge c'g_i$, rationalizing square roots gives
\begin{equation}\label{eq:subtraction}
(\sqrt{k_x}-\sqrt{k_y})^2
\le C\big[(\sqrt{g_x}-\sqrt{g_y})^2
 +(\sqrt{h_x}-\sqrt{h_y})^2\big].
\end{equation}
This follows from $k_x-k_y=(g_x-g_y)-(h_x-h_y)$ and $h_i\le g_i$. The $g$ term is bounded by the timestamp discrepancy; the $h$ term is bounded by projecting the already charged crossing region. Thus the model-dependent no-crossing mass is controlled. Union bounds for nonnegative discrepancy integrands allow overlapping windows and arbitrarily close boundaries. This establishes \eref{eq:cleanbudget}, including the richer comparison that reveals the actual opening cell. Truncation of a locally finite path gives the infinite-schedule case.

\subsection{Conditioning and censoring}
The noise calculation is conditional at the timestamp and uses the conditional-affinity decomposition, whose weight is the geometric mean of the two marginal densities. This is why erasure contributes exactly $q$ to the additional conditional information, while the timestamp contribution remains. Budget averaging is over the new seed after a common past; expensive rare seeds are allowed. Summing arbitrary unconditional information bounds for a data-selected future schedule would not justify adaptation.

The final censored experiment is a common measurable image of a sufficiently long finite primitive block, except for an undercoverage event. One includes the next gap to determine silence, and blanks the unfinished seed and tag. Its probability is bounded using independent blind times, not by assuming an independent number of completed reports. These steps are also explicit in the supplied native finite-plan elapsed converse, within its own stated hypotheses.

\section{Exact scope of the supplied adaptive converse}\label{app:formal}
The separate source-reference packet supplies the native declaration
\path{C184Adaptive.native_fixed_width_adaptive_elapsed} and the matching role declaration in its \path{src/Solution.lean}. We transcribe its exposed scope here. Upright predicate names denote the supplied Lean definitions; they are not replacements by the analytic assumptions of this article. To avoid a collision with the reference budget, the native existential constant \texttt{K} is written $C_*$, and the native budget variable \texttt{B} is written $K$. This is only a notation change.

\paragraph{Physical quantifiers.}
Fix a finite type $Z$, a measurable space on $Z$ with measurable singletons, and $w:\mathrm{Width}$ satisfying
\[
\mathrm{defect}(w)\le\mathrm{widthCap}.
\]
The endpoint asserts the existence of $C_*>0$ and
$c\in(\mathrm{left},\mathrm{right})$ with $\mathrm{level}(w,c)=0$, such that for every $\theta>0$ with $\theta^2\le1/400$ there exist $x,y:\mathrm{Knob}$ satisfying
\[
\begin{aligned}
&\mathrm{Nonreal}(\mathrm{device}(w,x),\theta),\\
&\mathrm{Separated}(\mathrm{device}(w,y),\theta).
\end{aligned}
\]
For both device comparisons
\[
\begin{aligned}
&(\mathrm{device}(w,x),\mathrm{device}(w,\mathrm{knob}(c))),\\
&(\mathrm{device}(w,x),\mathrm{device}(w,y)),
\end{aligned}
\]
every pair of measures $\mu,\nu$ satisfying the respective $\mathrm{Realizes}$ predicates obeys
\[
\mathrm{NativeAdaptiveElapsedBound}(Z,C_*,\theta,\mu,\nu).
\]
The same $w$ occurs in both devices and is fixed before $\theta$. The constant is quantified after $Z,w$; this signature alone does not assert a uniform constant across all widths or seed alphabets. The implications are conditional on realization. They do not, by themselves, supply existence of a realizing process.

\paragraph{The exact finite-plan class.}
A plan has nonnegative weights $p(z)$ summing to one, a finite set $S_z\subset[0,\infty)$, and a latch $v_z:\N\to\{0,1\}$. The latch is evaluated at the supplied physical interval index of the opening. The structure permits a switch mark at zero and does not require every partition mark to change the latch value. A policy consists of a table $(P_j)_{j\in\N}$ of such plans, all with the \emph{same} weights $p(z)$, and a measurable selector from each finite observed history to $j\in\N$. There is no uniform bound on the sizes of the finite switch sets across this table.

The literal budget premise, for every table entry, is
\begin{equation}\label{eq:formal-budget}
\begin{gathered}
\mathrm{meanBudget}(P_j,\gamma)\\
=\sum_{z\in Z}p(z)\sum_{t\in S_{j,z}}e^{-\gamma t}
\le K.
\end{gathered}
\end{equation}
The sum is the literal imported cost read from the owned native sources. It averages charges over the fresh seed for every selected plan, rather than capping each seed's schedule. Every supplied mark is charged, including a mark at zero or a redundant mark. The analytic budget \eref{eq:budget} instead charges strictly positive changes with free initialization. The two budgets are not identified here. Both hypotheses use the same policy and seed law.

\paragraph{Reports and deadline.}
The primitive report law is sampled independently each interval, together with an independent fresh seed and receiver action. The action probabilities are $1-q$ for erasure, $q(1+a)/2$ for keeping the latch, and $q(1-a)/2$ for flipping it. A visible report is
$Z\times(\R\times\mathrm{Option}\{0,1\})$: seed, delayed timestamp, and mark or erasure. The selector receives only past visible reports, not latent opening times or receiver actions.

The infinite primitive tape is mapped causally to these reports. At deadline $n$, report $j$ is retained precisely when the sum of nonnegative timestamp representatives through $j$ is at most $n$. Otherwise it is replaced by the same fixed blank with a false completion flag. Completion at equality is included. The unfinished interval's seed and mark are hidden. A test is any measurable event in this infinite flagged, censored sequence; write its probabilities as $P_f^n(A)$ and $P_h^n(A)$.

\paragraph{The numerical implication.}
The predicate first supplies functions $f,h:\R\to\R$ with
$\mathrm{gapLaw}(f)=\mu$ and $\mathrm{gapLaw}(h)=\nu$, both satisfying $\mathrm{GapRegular}$, defining probability measures, and giving probability one to strictly positive gaps. These are the source-level underlying gap laws; the native $\mathrm{reportLaw}$ then constructs the delayed opening/timestamp pair before encoding and censoring. For every
\[
\begin{gathered}
0<\gamma\le\min\{\mathrm{C184Tilt.window}/4,1\},\\
0\le q,a\le1,\qquad K,n\ge0,
\end{gathered}
\]
every policy satisfying \eqref{eq:formal-budget}, and every fixed blank, put
\begin{equation}\label{eq:formal-eta}
\eta=C_*\theta^4[\gamma+qa^2\min\{1,\gamma K\}].
\end{equation}
For each measurable test event $A$, the exact conclusion is
\begin{equation}\label{eq:formal-test}
\begin{gathered}
\eta\le1/1024,\quad P_f^n(A)\le1/8,\quad P_h^n(A)\ge7/8\\
\Longrightarrow\qquad \gamma n\eta>1/128.
\end{gathered}
\end{equation}
The source proves the native deadline comparison using a finite-report approximation with error at most $\exp(\gamma n)2^{-m}$ per model, and an event-probability bound $2\sqrt{m\eta}+2\exp(\gamma n)2^{-m}$. Thus the deadline observation, including its censor, is part of the proved statement.

\paragraph{Access and verification boundary.}
In the owned native source, $\mathrm{Realizes}$ asserts that the scalar gap law is the push-forward by the hitting time of a stopped process on a measurable probability space. Its process map is jointly measurable and satisfies the native martingale problem with the supplied filtration. The tests use native flux and generator values, integrated up to stopping. This is a premise on realizing laws, not their construction or an identification with the general analytic experiment. The compact package omits six hashed predecessors for replay. Saved role signatures, model readbacks, kernel checks and standard-axiom reports concern the recorded Lean 4.36.0 source state; no fresh replay or Comparator run is asserted.

This endpoint supplies no matching upper protocol, continuous-dither theorem, unrestricted locally finite clock class, unknown-recovery calibration, or full verification of Theorem~\ref{thm:main}. It also supplies no fixed-address movie theorem: those are the distinct statements in Proposition~\ref{prop:movie}. Any extension beyond the displayed finite-seed, countable-table scope requires a separate argument.

\begingroup
\interlinepenalty=10000
\bibliographystyle{unsrtnat}
\bibliography{references}
\endgroup
\end{document}